\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.45cm,headheight=15pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{16,62,136}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,linktoc=all,
hyperfootnotes=false,pdfauthor={Ziming Wang},
pdftitle={Spectral gaps for sparse conjugate involutions on products of compact classical groups}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\K}{\mathbb K}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{\bfseries\Large Spectral gaps for sparse conjugate involutions\\
on products of compact classical groups}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-0.8cm}
\begingroup
\renewcommand*{\thefootnote}{}
\endgroup
\begin{center}
\begin{minipage}{13cm}
\small\textbf{Abstract.}\quad
We construct a bounded set of conjugate involutions on finite or countable products of
$\SO(n_i)$, $\SU(n_i)$ and $\Sp(n_i)$, with $n_i\ge256$ and at most
$\exp((\log n)^A)$ copies of each type in dimension $n$. All but one generator can be
even permutations in every factor. Each row and column has at most two nonzero entries,
and at most $r_i$ rows in factor $i$ have two, where $2\le r_i\le n_i$.
For every nonempty finite $J$, the infimum of the absolute spectral gap over
irreducible representations supported exactly on $J$ has the optimal order
$\min(1,\sum_{i\in J}r_i/n_i)$, with constants depending only on $A$.
\end{minipage}
\end{center}

\tableofcontents

\section{Introduction}
\subsection{Background and motivation}

A permutation matrix can move all $n$ coordinates while preserving the fourth moment
$\sum_j |x_j|^4$ of every vector. If only $r$ rows of a rotation have more
than one nonzero entry, the average of this statistic over the images of the
coordinate vectors is at least $1-r/n$. How large a spectral gap is possible under
this restriction? On a product we allow a separate bound in each factor and seek
one set of generators for all representations.

Breuillard and Lubotzky \cite[p.~262, Problem~4.1]{BL} ask for symmetric sets of
a fixed number of topological generators of $\SO(n)$ with a spectral gap independent
of $n$. We consider $n\ge3$. For $\SO(2)$, simultaneous approximation of the angles
by rational multiples of $2\pi$ gives nonconstant characters arbitrarily close to
one on any prescribed finite set. Baer and Haah \cite[Theorems~3.18 and 3.54]{BH}
obtain uniform gaps for random Pauli rotations on special unitary and special orthogonal groups
in dimensions $2^s$ for $s\ge3$. These measures use a continuous choice of angle.

In the unitary case, Bourgain \cite{Bou} records
a question of Lubotzky, communicated by Varj\'u, about a uniform gap on $\SU(n)$.
Anshu, Balasubramanian, Haferkamp, Harrow and Tan \cite[Corollary~2.18]{ABHHT}
give a uniform gap with at most $5400$ generators for every $\SU(n)$, $n\ge2$.
Their result concerns all finite-dimensional unitary representations on the
orthogonal complement of the invariant vectors. Even their theorem in dimensions
$8^s$ implies the unrestricted orthogonal assertion by a short argument with
three real coordinate blocks, given in Section~\ref{sec:transfer}.

Two difficulties arise on passing to sparse generators and products. The fourth
moment limits the gap even if we allow arbitrarily many generators. Also, good
generators in each factor can fail to generate the product. For instance, identical
choices in two copies act trivially on a line in the tensor product of any
irreducible representation with its dual. Our construction allows independent
choices from fixed finite lists of rotations on disjoint triples in every factor by using commutators of two
permutation conjugates of a single matrix. The number of commutators stays bounded
as both the number of triples and the number of factors increase.

\subsection{Main results}

Write $G_n(\R)=\SO(n)$, $G_n(\C)=\SU(n)$ and $G_n(\HH)=\Sp(n)$.
Here $\Sp(n)$ is the compact symplectic group acting on the right quaternionic
vector space $\HH^n$ by left multiplication. A row is \emph{mixed} if it has at
least two nonzero entries. Fix $A>0$ and let
$$
G=\prod_{i\in I}G_{n_i}(\K_i),\quad
\K_i\in\{\R,\C,\HH\},\quad n_i\ge256,\quad 2\le r_i\le n_i,
$$
where $I$ is nonempty and finite or countable, and each $r_i$ is an integer.
For each type and dimension assume that
\begin{equation}\label{eq:copies}
\#\{i\in I:(\K_i,n_i)=(\K,n)\}\le\exp((\log n)^A).
\end{equation}

All representations are continuous and unitary. For an irreducible $\pi$ write
$J(\pi)$ for the set of factors acting nontrivially. This support is finite.
Indeed, $\pi$ is finite dimensional by compactness. A sufficiently small
neighborhood of the identity in a fixed unitary group contains no nontrivial
subgroup, as is seen by taking powers of any eigenvalue different from one.
Continuity therefore puts the entire product outside finitely many coordinates
in the kernel. The finite product decomposition gives
$\pi=\bigotimes_{i\in J(\pi)}\pi_i$ with all $\pi_i$ irreducible and nontrivial.

For a nonempty finite symmetric set $S\subseteq G$ and a finite $J\subseteq I$ let
$$
T_S(\pi)=\frac1{|S|}\sum_{g\in S}\pi(g),\quad
\gamma_J(S)=\inf_{J(\pi)=J}(1-\|T_S(\pi)\|),\quad
\omega(J)=\min\left(1,\sum_{i\in J}\frac{r_i}{n_i}\right),
$$
where the infimum runs over irreducibles. In particular $\omega(\varnothing)=0$.
Write $\gamma(S)$ for the absolute gap on the orthogonal complement of constants
in the regular representation.

\begin{theorem}\label{thm:main}
There exist $c_A>0$ and $C_A<\infty$ such that every product as above admits
a set $S$ of at most $C_A$ involutions in one conjugacy class satisfying
\begin{equation}\label{eq:gap}
1-\|T_S(\pi)\|\ge c_A\omega(J(\pi))
\quad\text{for every irreducible }\pi.
\end{equation}
In factor $i$ each generator has negative eigenspace of dimension
$4\lfloor n_i/32\rfloor$ over $\K_i$, at most two nonzero entries per row
and column, and at most $r_i$ mixed rows. Its entries belong to
$$
\{0,\ \pm1,\ \pm7/25,\ \pm24/25,\ (3\pm4\mathrm i)/5,\ (3\pm4\mathrm j)/5\}
\cap\K_i.
$$
The set can be chosen to satisfy either of the following additional requirements.
\begin{enumerate}
\item All but one generator are even permutation matrices in every factor.
\item Every generator is conjugate to one fixed member of $S$ by a tuple of
even permutation matrices.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:upper}
For every nonempty finite symmetric set $S$ whose elements have at most $r_i$
mixed rows in factor $i$ and every nonempty finite $J\subseteq I$,
$$
\gamma_J(S)\le4\omega(J).
$$
Consequently both choices in Theorem~\ref{thm:main} satisfy
$$
\gamma_J(S)\sim_A\omega(J),\quad
\gamma(S)\sim_A\inf_{i\in I}r_i/n_i.
$$
\end{theorem}

The upper bound needs only one test representation for each $J$. Individual
irreducibles on that support may have larger gaps. We do not address the
optimal range of multiplicities in \eqref{eq:copies}. Taking $r_i=n_i$ gives a
uniform gap even for a product containing every type in every dimension
$n\ge256$. With $r_i=2$ in unbounded dimensions the global gap vanishes,
while each fixed nonempty finite support still has a positive gap. In either
case $S$ generates a dense subgroup. Otherwise the quotient by the closure of
the generated subgroup would give nonconstant $S$-invariant functions in
$L^2(G)$, contradicting \eqref{eq:gap} by Peter--Weyl. These statements
concern Haar space. The walk from a point has finite support at every finite time.

\begin{corollary}\label{cor:spin}
Replace any of the orthogonal factors by $\Spin(n_i)$ and choose an arbitrary
lift of each generator. The lifts remain conjugate involutions and satisfy the
same gap estimates. The estimates also hold on every closed central quotient
of the resulting product. The row and entry conditions concern the underlying
matrix representatives, and support on a quotient is read after pullback.
\end{corollary}

\subsection{Organization}

Section~\ref{sec:haar} computes the gap for a Haar update on one coordinate
block and estimates the gap for a matching of triples.
Section~\ref{sec:perm} gives the simultaneous permutation estimate needed for
repeated factors. Section~\ref{sec:local} constructs the sparse involution.
Section~\ref{sec:proof} proves the two gap estimates and treats covers and
quotients. Section~\ref{sec:transfer} returns to the dimension question.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item Haar measures have mass one. We write $L^2_0$ for the mean zero subspace
and use the right translations $f(x)\mapsto f(xg)$.
\item We suppress the representation in $gv$ when it is understood. For a
nonempty subset $Y$ write $d_Y(v)=\sup_{g\in Y}\|gv-v\|$. Unitarity gives
$d_{YZ}(v)\le d_Y(v)+d_Z(v)$ and $d_{Y^{-1}}(v)=d_Y(v)$.
\item We use $[g,h]=ghg^{-1}h^{-1}$. The constants in $\lesssim_A$ depend
only on $A$, and $\sim_A$ denotes the two inequalities in opposite directions.
Constants without a subscript are absolute.
\end{itemize}

\section{Haar rotations on coordinate blocks}\label{sec:haar}

\subsection{The gap for a single block}

We first work in $G_n=G_n(\K)$ and allow $n\ge2$. Write
$b=\dim_{\R}\K/2$. For $B\subseteq\{1,\ldots,n\}$ of size $q\ge2$, let $P_B$
be Haar averaging over the copy of $G_q$ acting on $B$ and fixing all remaining
coordinates. In every representation $P_B$ is the orthogonal projection onto
the fixed space of this subgroup. Define
$$
D_B=I-P_B,\quad H_{n,q}=\sum_{|B|=q}D_B.
$$
We use the recursion of Carlen, Carvalho and Loss \cite[Section~6]{CCL} for
the real pair walk. For full unitary blocks on the full unitary group,
Alon and Puder \cite[Theorem~1.4]{AP} give the corresponding formula even for
mixtures of block sizes. The distinction between $\mathrm U(q)$ and $\SU(q)$
matters for a lower bound, since a smaller subgroup has a larger fixed space.

\begin{proposition}\label{prop:haar}
For $2\le q\le n$, the bottom of the spectrum of $H_{n,q}$ on $L^2_0(G_n)$ is
\begin{equation}\label{eq:lambda}
\lambda_{n,q}=\binom{n-2}{q-2}\frac{nb+1}{qb+1}.
\end{equation}
\end{proposition}

\begin{proof}
For $n=q$ the operator is the identity on $L^2_0$. Suppose $n>q$ and denote by
$X_i$ the $i$th column of a Haar matrix. The fibers of $X_i$ are left cosets
of the stabilizer of the $i$th coordinate vector. Thus conditional expectation
$E_i$ given $X_i$ is the projection associated with the complementary
$(n-1)$-block. The column $X_i$ is uniform on the unit sphere, and conditionally
on $X_i=x$ each other column is uniform on the unit sphere of $x^\perp$
over $\K$. Indeed, the stabilizer $G_{n-1}$ acts transitively on that sphere,
also when $n=3$ and $\K=\R$.

Let $Kf(x)$ denote this last spherical average. The two columns have exchangeable
joint law, since one can interchange them and change the sign of a third
column to preserve the determinant. Thus $K$ is self-adjoint. Let $R$ average
the maps $x\mapsto xu$ over unit scalars $u\in\K$. Then $RK=KR=K$.
For $|z|=1$ set $h_z(x)=|z^*x|^2$ and let $W_j$ be the span of all $h_z^a$
with $0\le a\le j$. Their union is dense in the range of $R$. To see this,
approximate continuous functions by polynomials in real coordinates and use
polarization to express homogeneous polynomials as linear combinations of
powers of real linear forms. Up to a scalar each form is
$\operatorname{Re}(z^*x)$. Averaging an odd power gives zero, and averaging
power $2a$ gives a positive multiple of $h_z^a$ by invariance of the scalar
measure. This argument uses right multiplication also over $\HH$.

The squared length of the projection of $z$ onto $x^\perp$ is $1-h_z(x)$.
On the unit sphere of $\K^l$, $l\ge2$, the squared modulus of one coordinate
has the $\operatorname{Beta}(b,(l-1)b)$ law, by normalizing a vector of
independent real Gaussians. With $(t)_j=t(t+1)\cdots(t+j-1)$ we obtain
$$
Kh_z^j=\frac{(b)_j}{((n-1)b)_j}(1-h_z)^j.
$$
Thus $K$ preserves $W_j$ and acts modulo $W_{j-1}$ by the scalar
$\eta_j=(-1)^j(b)_j/((n-1)b)_j$. Self-adjointness gives this same action
on $W_j\ominus W_{j-1}$. On the complement of the range of $R$ the action
is zero. Since $|\eta_{j+1}/\eta_j|=(b+j)/((n-1)b+j)<1$, the spectrum on
mean zero functions lies between $\eta_1$ and $\eta_2$.

On the direct sum of $n$ mean zero sphere spaces define
$U(f_1,\ldots,f_n)=\sum_i f_i(X_i)$. On $L^2_0(G_n)$,
$UU^*=\sum_i E_i$, while $U^*U$ has diagonal blocks $I$ and all other
blocks $K$. On constant tuples and on tuples of sum zero it acts by
$I+(n-1)K$ and $I-K$, respectively. Hence
\begin{equation}\label{eq:columns}
\left\|\sum_i E_i\right\|
=\|U^*U\|\le1+\max\left\{\frac{b+1}{(n-1)b+1},\frac1{n-1}\right\}
=1+\frac{b+1}{(n-1)b+1}.
\end{equation}
On each coset of the stabilizer, subtract the conditional mean and apply
the induction hypothesis. Integrating and summing in $i$ counts each
$q$-block $n-q$ times. By \eqref{eq:columns},
$$
(n-q)H_{n,q}\ge\lambda_{n-1,q}\sum_i(I-E_i)
\ge\lambda_{n-1,q}\frac{(n-2)(nb+1)}{(n-1)b+1}I.
$$
The last coefficient equals $(n-q)\lambda_{n,q}$.

For equality let $x_i=|g_{1i}|^2$ and $F=\sum_i x_i^2$. Right translation
randomizes the entries of the first row in $B$ at fixed total squared length.
The sphere moment gives
$$
P_B\sum_{i\in B}x_i^2=\frac{b+1}{qb+1}\left(\sum_{i\in B}x_i\right)^2,\quad
\sum_{|B|=q}\left(\sum_{i\in B}x_i\right)^2
=\binom{n-2}{q-1}F+\binom{n-2}{q-2},
$$
using $\sum_i x_i=1$. The coefficient of $F$ in $H_{n,q}F$ is
$$
\binom{n-1}{q-1}-\frac{b+1}{qb+1}\binom{n-2}{q-1}
=\lambda_{n,q}.
$$
The remaining term is constant, and $H_{n,q}F$ has mean zero. Thus
$F-\int F$ is an eigenfunction. It is nonzero since the first row is uniform
on the sphere.
\end{proof}

\subsection{Disjoint triples}

Let $M$ be uniformly distributed over matchings of $m$ disjoint triples,
$1\le m\le\lfloor n/3\rfloor$. Projections on disjoint blocks commute, so
$$
Q_M=\prod_{B\in M}P_B,\quad H_M=\sum_{B\in M}D_B
$$
satisfy $Q_M^2=Q_M=Q_M^*$ and $Q_MH_M=0$. Chen, Qin, Song, Yao and Zhao
\cite[Theorems~3.2 and 4.1]{Chen} study mixing for a parallel pair walk on complex Stiefel manifolds.
Here we need a bound for all irreducibles of the group and all matching sizes.

\begin{lemma}\label{lem:matching}
If $n\ge256$, then in every nontrivial irreducible representation of $G_n$,
\begin{equation}\label{eq:matching}
I-\E Q_M\ge\frac{m}{10n}I.
\end{equation}
\end{lemma}

\begin{proof}
Write $H=H_{n,3}$, $p=m/\binom n3$ and $L=\E H_M=pH$.
By Peter--Weyl and Proposition~\ref{prop:haar},
$$
L\ge\frac{6m(nb+1)}{n(n-1)(3b+1)}I\ge\frac{m}{2(n-1)}I.
$$
Two distinct triples occur together with probability zero if they intersect
and with probability $u=p(m-1)/\binom{n-3}3$ otherwise. Since
$\binom n3/\binom{n-3}3\le(1+3/(n-5))^3\le6/5$, we have $u\le6p^2/5$.
Expanding the square gives
$$
\E H_M^2=pH+u\left(H^2-H-
\sum_{\substack{B\ne C\\B\cap C\ne\varnothing}}D_BD_C\right).
$$
Pairing both orders in this sum gives
$-D_BD_C-D_CD_B\le D_B+D_C$ by positivity of $(D_B+D_C)^2$.
Each $B$ has at most $3\binom{n-1}2$ neighbors and
$3p\binom{n-1}2=9m/n\le3$. Consequently
$$
\E H_M^2\le\frac{23}5L+\frac65L^2.
$$
For $w=L^{-1}v$ we now have
$$
\begin{aligned}
\|v\|^4
&=\left|\E\ip{(I-Q_M)v}{H_M w}\right|^2\\
&\le\ip{(I-\E Q_M)v}{v}\,\ip{(\E H_M^2)w}{w}\\
&\le\ip{(I-\E Q_M)v}{v}
\left(\frac{46(n-1)}{5m}+\frac65\right)\|v\|^2.
\end{aligned}
$$
The parenthesis is at most $10n/m$ since $m\le n/3$. The inverse was applied
only to $v$, so the argument requires no commutation of $L$ with $H_M$.
\end{proof}

\section{Independent permutations in repeated factors}\label{sec:perm}

Let $P=\prod_{i\in I}\Alt(n_i)$, embedded in $G$ by permutation matrices.
A bound on displacement by \emph{all} of $P$ will let us choose the positions
of the triples independently, even in isomorphic factors. The underlying
construction is due to Bartholdi and Kassabov \cite[Theorems~3, 5 and 7,
Corollaries~14 and 15]{BK}. Their Corollary~14 supplies alternating group
powers as quotients of one Kazhdan group. We give a direct proof of the
estimate we need, using two fixed binary operations to distinguish the
coordinates of a finite vector space. This avoids estimates for the number
of algebras with trivial automorphism group.

\subsection{Alternating groups on vector spaces}

Choose an integer $d\ge2$ with $d+1>A$, set $t=2d+2$ and fix a prime
$p>(t-1)^2$, all depending only on $A$. Let
$$
N_k=p^{tk}-1,\quad L_k=p^{k^{d+1}},\quad
P_*=\prod_{k\ge1}\Alt(N_k)^{L_k}.
$$

\begin{lemma}\label{lem:powers}
There is a finite $X_*\subseteq P_*$, of size bounded in terms of $d,p$,
such that $d_{P_*}(v)\lesssim_A d_{X_*}(v)$ in every representation.
\end{lemma}

\begin{proof}
For a given $k$ let $V=\F_p^k$ with standard basis $e_1,\ldots,e_k$,
and let $\sigma$ cyclically permute the basis. Use the binary operations
$$
B(x,y)=\sigma(x_1y_1,\ldots,x_ky_k),\quad C(x,y)=x_1y_1e_1.
$$
Index the $L_k$ copies by all $d$-linear maps $\Phi:V^d\to V$.
There are $k^{d+1}$ independent coefficients. In each copy the point set
is $V^t\setminus\{0\}$. Number its $V$-coordinates from $0$ to $t-1$,
write them as $z_i$ and denote by $\tau_i(f)$ the permutation adding
$f$ to $z_i$, where $f$ is independent of $z_i$ and vanishes at the origin.

We use $t$ finite subgroups of simultaneous permutations. For $1\le i<t$,
let $H_i$ consist of $\tau_i(cz_{i+1})$, $c\in\F_p$, with indices taken
modulo $t$. For $H_0$ take $\tau_0(f)$ for all linear combinations of
$$
z_1,\quad B(z_1,z_2),\quad C(z_1,z_2),\quad \Phi(z_1,\ldots,z_d).
$$
In each expression the coefficients are common to all copies, and the
operations are evaluated in the copy in question. Each subgroup is abelian
of exponent dividing $p$, so its permutations are even. Set $X_*=\bigcup_i H_i$.
This set has at most $p^4+(t-1)p$ members.

We first show that the group generated by $X_*$ projects onto every finite
subproduct. Fix such a subproduct. The linear shears generate the elementary
matrices on the $t$ positions, since commutators along a directed path give
the elementary shear between its endpoints. Gaussian elimination therefore
gives $\mathrm{SL}_t(\F_p)$. In particular, every even permutation of the
positions is available. We can use each operation with any prescribed distinct
input and output positions. Two unused positions suffice to correct parity.

A polynomial here is built from variables by linear combinations and the
three operations $B,C,\Phi$, without constant terms. For any set $D$ of
at most $d+1$ input positions and any $i\notin D$, the generated group
contains $\tau_i(f)$ for every polynomial in $(z_j)_{j\in D}$.
For the induction on expressions, the case of linear forms follows from
the elementary shears, and addition corresponds to multiplication of shears.
For an operation $T$ of arity $a\le d$ choose $a$ distinct spare positions
$u_1,\ldots,u_a$ outside $D\cup\{i\}$, possible since $t=2d+2$.
Starting with $\tau_i(T(z_{u_1},\ldots,z_{u_a}))$, successively take
commutators with the available $\tau_{u_j}(f_j)$, in the order
$[\tau_{u_j}(f_j),\tau_i(\cdot)]$. Each replaces the argument $z_{u_j}$
by $-f_j$, by multilinearity. Inverting if necessary gives
$\tau_i(T(f_1,\ldots,f_a))$.

We next interpolate one-variable polynomials simultaneously in the chosen
copies, as in \cite[Lemma~8]{BK}. In each algebra $(V,B,C,\Phi)$ any
nonzero vector generates the whole space. Repeatedly applying $x\mapsto B(x,x)$
brings a nonzero entry to the first position. If the resulting vector is $y$, then
$C(y,y)=y_1^2e_1$ gives $e_1$ after rescaling. Successive
squarings under $B$ give the remaining basis vectors. Also $e_1$ is the
unique nonzero idempotent for $C$. An isomorphism must therefore preserve
every basis vector and hence every coefficient of $\Phi$.

For each copy and each nonzero $a\in V$ make one request for the value
$f(a)$. Every assignment of values to this finite list is attained by a
single polynomial. Indeed, suppose evaluation onto the first $l$ entries
is surjective. The image at the next entry of the kernel of these $l$
evaluations is a subalgebra. If it is nonzero it is the whole next algebra,
giving the induction step. Otherwise the next evaluation factors through
a surjective linear homomorphism of algebras from the product of the first
$l$ algebras to the next. Its restriction to some factor is nonzero and
therefore an isomorphism, since both kernel and image of the restriction
are subalgebras. Two restrictions cannot be nonzero, since cross products
under $C$ vanish in the product whereas $C(e_1,e_1)=e_1$ in the target.
Thus the homomorphism is one projection followed by an isomorphism.
Evaluating the variable itself would then give a repeated request, contrary
to the choice of the list. This proves the assertion, starting with the
single-entry case proved above.

It follows that in any one copy we can add an arbitrary function of one
other coordinate vanishing at zero, leaving all other copies unchanged.
These permutations act triply transitively on $V^t\setminus\{0\}$.
Indeed, send up to three distinct points in turn to
$(a_j,0,\ldots,0)$ for prescribed distinct nonzero $a_j\in V$. If the next
point lies on the first axis, its first coordinate differs from those already
placed, so a function of that coordinate can create a nonzero entry off the
axis while fixing the earlier points. Using such an entry, set the first
coordinate to $a_j$, then clear every other coordinate by functions of the
first. All earlier points stay fixed.

To obtain a $3$-cycle, split the $t$ positions into two sets of size $d+1$.
Add $e_1$ to one position in the first set precisely when all entries of the
second set equal $e_1$. This shear is available by taking the $C$-product
of the one-variable functions $e_1{\bf1}_{\{e_1\}}$ in the selected copy
and zero in all others. Take the reverse construction, adding $e_1$ to
one position of the second set with the first set prescribed.
The supports meet only at the all-$e_1$ point $x$. For two permutations
$u,v$ with this property the commutator is the cycle
$(x,ux,vx)$, as follows by applying its four factors. Triple transitivity
now gives every $3$-cycle in that copy. Since these generate the alternating
group, the projection onto the chosen finite product is onto.

It remains to bound displacements independently of this finite product.
For $i\ne j$, commutators of $H_i$ with $H_j$ are central in the group
they generate and have order dividing $p$. For two linear shears the
only noncommuting case is a path of length two. For $H_0$ and $H_j$ with
$1\le j\le d$, the commutator adds to $z_0$ a difference of $f$ obtained
by shifting $z_j$ by a multiple of $z_{j+1}$. This difference is independent
of $z_j,z_0$ by separate linearity of each term in the variables it uses.
For $j=t-1$ the commutator adds a multiple of $f$ to $z_{t-1}$ and
$f$ uses neither $z_0$ nor $z_{t-1}$. The remaining pairs commute.

In a representation of the finite product let $P_i$ average over $H_i$,
$D_i=I-P_i$ and $D=\sum_i D_i$. On each irreducible summand for a pair
$H_i,H_j$ the central commutators act by scalars. If all act trivially
the projections commute. Otherwise choose $a\in H_i$, $b\in H_j$ with
$[a,b]$ acting by a primitive $p$th root of unity. For $v$ fixed by $H_i$,
the vectors $b^l v$, $0\le l<p$, lie in distinct eigenspaces of $a$.
Averaging over $\langle b\rangle$ gives $\|P_jv\|\le p^{-1/2}\|v\|$.
Consequently $P_i+P_j\le(1+p^{-1/2})I$ on this summand, by bounding the
norm squared of the addition map from the two fixed spaces.
Thus $(D_i+D_j)^2\ge(1-p^{-1/2})(D_i+D_j)$, also valid in the commuting case.
Expanding and summing the cross terms yields
$$
D^2\ge\left(1-\frac{t-1}{\sqrt p}\right)D.
$$
The common fixed space is the fixed space of the entire finite product.
The inequality passes to all representations of $P_*$ by Peter--Weyl,
since each irreducible factors through a finite subproduct. If $v^\perp$
is the component orthogonal to the fixed space, then
$$
\left(1-\frac{t-1}{\sqrt p}\right)\|v^\perp\|^2
\le\ip{Dv}{v}=\frac12\sum_i\frac1{|H_i|}\sum_{g\in H_i}\|gv-v\|^2
\le\frac t2 d_{X_*}(v)^2.
$$
Since $d_{P_*}(v)\le2\|v^\perp\|$, this completes the proof.
\end{proof}

\subsection{Passage to arbitrary degrees}

\begin{lemma}\label{lem:perm}
Under \eqref{eq:copies} there is a finite $X\subseteq P$, of size bounded
in terms of $A$, such that in every representation
\begin{equation}\label{eq:perm}
d_P(v)\lesssim_A d_X(v).
\end{equation}
\end{lemma}

\begin{proof}
For all $k\ge k_0(A)$ the number of factors with $N_k\le n_i<N_{k+1}$
is at most
$$
3N_{k+1}\exp((\log N_{k+1})^A)\le L_k.
$$
Indeed the logarithm on the left is $O_A(k+k^A)$, whereas
$\log L_k=k^{d+1}\log p$. Choose any $N_k$ points in each such factor.
The product of the alternating groups on the chosen blocks is a quotient
of $P_*$ by projection onto distinct copies. Lemma~\ref{lem:powers}
applies to that product. The finitely many smaller degrees together give
a finite group of order bounded in terms of $A$ by \eqref{eq:copies}.
Include all its elements, extended by the identity, in $X$.

An even permutation on at least five points is a product of at most four
even permutations of square one. On each cycle the maps $j\mapsto-j$ and
$j\mapsto1-j$ in cyclic coordinates give a factorization by two reflections.
Combine them over the cycles. If the two factors are odd, extract one
transposition from each and place the two next to each other in the middle.
Identical transpositions cancel and disjoint ones give one even involution.
If they meet in one point, multiply each by the same transposition outside
their union. This gives two even involutions with unchanged product.

In each large degree partition the points into classes of size at most
$\lfloor N_k/4\rfloor$. The number of classes can be bounded in terms of
$A$ because $N_{k+1}/N_k$ is bounded. For each union of up to four classes
choose an $N_k$-point block containing it. Pad the resulting lists by
repetitions to a common bounded length. For an even involution, pair its
transpositions and assign each pair to one block containing the four points.
The pairs commute, so their products can be taken in list order, using the
identity at empty positions. This works in all factors at once.
At each list position include in $X$ the image of $X_*$ for that block
product. The triangle inequality applied to at most four traversals of
the list, together with the small factors, gives \eqref{eq:perm}.
\end{proof}

\section{A sparse involution and its commutators}\label{sec:local}

\subsection{Rotations on three coordinates}

In $G_3(\K)$ define
$$
D=\operatorname{diag}(-1,1,-1),\quad
a=\begin{pmatrix}3/5&4/5&0\\-4/5&3/5&0\\0&0&1\end{pmatrix},\quad
F=aDa^{-1},\quad
M(u)=\begin{pmatrix}0&u&0\\\bar u&0&0\\0&0&-1\end{pmatrix}
$$
for $|u|=1$. The leading block of $F$ is
$\frac1{25}\left(\begin{smallmatrix}7&24\\24&-7\end{smallmatrix}\right)$.
Each of $D,F,M(u)$ is an involution with two negative eigenvalues.
Let $\mathcal L_{\K}$ consist of the identity and the matrices
$$
[D,F],\quad [M(u),M(1)],\quad
u\in\{(3+4\mathrm i)/5,(3+4\mathrm j)/5\}\cap\K,
$$
together with their inverses and all conjugates by coordinate permutations.
The real commutator $[D,F]$ and its inverse occur over every $\K$.

\begin{lemma}\label{lem:local}
There is an absolute $\delta>0$ such that in any representation of
$G_3(\K)$ the uniform average over $\mathcal L_{\K}$ has norm at most
$1-\delta$ on the orthogonal complement of the invariant vectors.
\end{lemma}

\begin{proof}
As $DaD=a^{-1}$, multiplication gives
$$
[D,F]=a^{-4},\quad [M(u),M(1)]=\operatorname{diag}(u^2,\bar u^2,1).
$$
The angle $\theta=\arccos(3/5)$ is an irrational multiple of $\pi$.
Otherwise $2\cos\theta=6/5$ would be a rational algebraic integer.
The closed subgroup generated by $\mathcal L_{\K}$ thus contains the
circle of real rotations in every coordinate plane. Over $\C$ and $\HH$
it also contains the one-parameter groups of opposite phases on any pair
of coordinates in the indicated imaginary directions.

Let $E_{jk}$ be the matrix units. The real rotations already generate
$\SO(3)$. In the complex case, taking brackets of
$\mathrm i(E_{jj}-E_{kk})$ with $E_{jk}-E_{kj}$ gives the imaginary
symmetric directions, completing a spanning set for $\mathfrak{su}(3)$.
In the quaternionic case,
$$
[\mathrm i(E_{11}-E_{22}),\mathrm j(E_{11}-E_{33})]_{\rm Lie}
=2\mathrm kE_{11}.
$$
Brackets with the phase differences give $\mathrm i E_{11}$ and
$\mathrm j E_{11}$ as well. Permuting coordinates supplies all imaginary
diagonals. Their brackets with real rotations supply the imaginary
off-diagonal directions, giving all of $\mathfrak{sp}(3)$.
Connectedness now gives density in each group.

The matrix units with real and imaginary coefficients just used give real
bases by selecting independent diagonal differences in the complex case.
Conjugation by any member of the list has algebraic entries in these bases,
since the matrix coordinates are rational in the real scalar bases and
quaternion multiplication has integral structure constants.
The groups $\SO(3),\SU(3),\Sp(3)$ are compact and connected with simple Lie
algebra. The density proved above makes the uniform measure adapted. Theorem~1.2 of
Benoist and de Saxc\'e \cite{BdS} gives spectral radius less than one
on $L^2_0$ of each group. The measures are symmetric, so this bounds the
operator norm. Peter--Weyl and the minimum of the three gaps give $\delta$.
\end{proof}

\subsection{Realizing independent choices with one matrix}

In a factor of dimension $n$ with at most $r$ mixed rows allowed, let
\begin{equation}\label{eq:counts}
s=4\lfloor n/32\rfloor,\quad
m=\min(\lfloor r/2\rfloor,\lfloor n/256\rfloor),\quad
h=\lfloor n/128\rfloor.
\end{equation}
For $n\ge256$ and $2\le r\le n$ these integers satisfy
$$
n/16\le s\le n/8,\quad m\ge r/512,\quad h\ge n/256,\quad
5m+h\le7n/256\le s/2.
$$
Here $\lfloor x\rfloor\ge x/2$ for $x\ge1$ suffices for the lower bounds.

Place $s/2$ disjoint triples in the factor. On $m$ triples each use $D$,
$F$, $M(1)$ and each of the available $M(u)$ with $u\ne1$ from the list.
Reserve another $h$ triples for $M(1)$ and use $D$ in every remaining triple.
Let $W_i$ be the resulting matrix extended by the identity, and set
$W=(W_i)_{i\in I}$. The negative dimension is $s$. The only mixed rows
are the $2m$ rows from $F$, and the columns obey the same restriction.

\begin{lemma}\label{lem:mask}
In each factor choose any matching of $m_i$ triples with $m_i$ as in
\eqref{eq:counts}. On each triple prescribe any member of $\mathcal L_{\K_i}$
in any chosen coordinate order. Let $z$ act by these matrices and by the
identity elsewhere. Then in every representation of $G$,
$$
\|zv-v\|\lesssim d_P(v)+\|Wv-v\|.
$$
\end{lemma}

\begin{proof}
Fix one commutator in one coordinate order. An inverse is obtained by
reversing the two arguments. In each factor take as targets the triples
assigned this choice, at most $m_i$ in number. Place two permutation
conjugates of $W_i$ so that their blocks on the targets are the two
arguments in the required order. Each occurs often enough. Place all
their other triples on mutually disjoint points outside the targets.
The two copies together require at most $3s$ points, leaving at least
two points to correct the parity of each permutation. When the choice
is unavailable or no triple requires it, place the two copies disjointly.
The commutator acts as prescribed on the targets and trivially elsewhere.

The permutations in each of these two relabelings combine across the
factors to elements of $P$. The number of commutators,
orientations and coordinate orders is bounded by an absolute constant. Their product realizes
$z$, and each conjugate of $W$ by an element of $P$ moves $v$ by at most
$2d_P(v)+\|Wv-v\|$. This proves the bound.
\end{proof}

\section{Proof of the spectral gap estimates}\label{sec:proof}

\subsection{Comparison with independent Haar averages}

Take $X$ from Lemma~\ref{lem:perm}, let $Y=X\cup\{W\}$ and fix an irreducible
$\pi$ with nonempty support $J$. First choose a matching $M_i$ of $m_i$
triples in every factor $i\in J$, and write $\mathcal M=(M_i)_{i\in J}$.
Choose the letters on all these triples independently and uniformly from
their respective lists, with identity actions elsewhere. The resulting
$z$ satisfies $\|zv-v\|\lesssim_A d_Y(v)$ by Lemmas~\ref{lem:perm}
and~\ref{lem:mask}.

The joint Haar projection for these triples is
$Q_{\mathcal M}=\bigotimes_{i\in J}Q_{M_i}$. Restrict $\pi$ to the product
of all the triple groups. On each nontrivial irreducible summand at least
one tensor factor is nontrivial. Its letter average has norm at most
$1-\delta$ by Lemma~\ref{lem:local}, and the remaining averages are
contractions. Independence makes the full average their tensor product.
Hence
$$
\delta\ip{(I-Q_{\mathcal M})v}{v}
\le\frac12\E\left(\|zv-v\|^2\mid\mathcal M\right)
\lesssim_A d_Y(v)^2.
$$
Now choose the matchings independently and uniformly. Positivity of their
projection averages and \eqref{eq:matching} give
\begin{equation}\label{eq:product}
\|\E Q_{\mathcal M}\|=\prod_{i\in J}\|\E Q_{M_i}\|
\le\prod_{i\in J}\left(1-\frac{m_i}{10n_i}\right)
\le\exp\left(-\frac1{5120}\sum_{i\in J}\frac{r_i}{n_i}\right).
\end{equation}
For $u\ge0$, $1-e^{-u/5120}\ge(1-e^{-1/5120})\min(1,u)$ by concavity
on $[0,1]$ and monotonicity thereafter. We conclude that
$\omega(J)\|v\|^2\lesssim_A d_Y(v)^2$. The passage from $X$ to $P$ used
the displacement estimate \eqref{eq:perm} throughout. No bound on the
word diameter of an alternating group is needed.

\subsection{Two constructions by conjugate involutions}

To retain the estimate while imposing the conjugacy condition, we express
each element of $X$ as a product of a bounded number of involutions of
the required kind. In each factor first use the factorization into four
even permutations of square one from Lemma~\ref{lem:perm}, inserting
identities where necessary. Write $n,s,h$ for the local parameters.

For choice \textup{(i)}, group the disjoint transpositions in each such
permutation into batches of $a$ transpositions, $a$ even and $a\le2s$.
Four batches suffice since there are at most $n/2$ transpositions and
$s\ge n/16$. Divide a batch into two halves. Adjoin to each half the
same $s-a/2$ pairwise disjoint transpositions outside the batch.
This takes $2s+a\le4s\le n$ points. Both resulting permutations are
even involutions with exactly $s$ transpositions and their product
is the batch. For an empty batch the two permutations coincide.

For choice \textup{(ii)}, take batches of $2a$ transpositions with
$0\le a\le h$. At most $64$ batches are needed since $h\ge n/256$.
In $a$ of the reserved $M(1)$ blocks of $W_i$, move the two interchanged
coordinates of each block to fresh positions by swapping them individually
with unused points. This permutation is even, and there are enough points
since $3s/2+2h<n$. Each negative third coordinate stays in place. Multiplying
$W_i$ by its conjugate gives the original $a$ swaps and the $a$ new ones,
since all unchanged blocks and the negative signs cancel. Any prescribed
batch of $2a$ disjoint transpositions is an even permutation conjugate of
this product, as $4a\le4h\le n-2$ leaves two points to adjust parity.
Thus each batch, including an empty one, is the product of two even
permutation conjugates of $W_i$.

Use empty batches to synchronize the lengths in every factor. In either
construction take $S$ to consist of $W$ and all global involutions used
for elements of $X$, discarding duplicates. We have $|S|\lesssim_A1$
and $d_Y(v)\lesssim d_S(v)$. Every generator has the prescribed entries
and negative dimension. Orthogonal eigenspace decompositions show that
all these involutions are conjugate, also over $\HH$. For $\R$ and $\C$
one may adjust the determinant of the conjugating isometry on an eigenline.
Since $d_S(v)^2\le2|S|\ip{(I-T_S(\pi))v}{v}$, there exists $\alpha_A>0$
such that for all irreducibles, including the trivial one,
\begin{equation}\label{eq:top}
\ip{T_S(\pi)v}{v}\le(1-\alpha_A\omega(J(\pi)))\|v\|^2.
\end{equation}

\subsection{Absolute gaps and spin covers}

Let $\widetilde G\to G$ be any of the covers in Corollary~\ref{cor:spin},
including the identity map. In an orthogonal factor the two lifts of
the sign change on the first $s$ coordinates are $\pm e_1\cdots e_s$
in the Clifford convention $e_j^2=-1$. Their square is
$(-1)^{s(s+1)/2}=1$ since $4\mid s$. The transformation changing signs
on one negative and one positive axis preserves orientation. Its lift
conjugates these two elements, since exactly one factor in the Clifford
product changes sign. Thus any lifts of our generators form a set
$\widetilde S$ of conjugate involutions.

Fix an irreducible $\rho=\bigotimes_{i\in J}\rho_i$ of $\widetilde G$
on $V=\bigotimes_{i\in J}V_i$, with $J\ne\varnothing$. For a unit vector
$v\in V$ let $R_v=vv^*$. The conjugation representation on
$\operatorname{End}(V)$ factors through $G$ by Schur's lemma, since the
covering kernel is central. Split each $\operatorname{End}(V_i)$ into the
orthogonal sum of scalars and trace zero operators for the Hilbert--Schmidt
inner product. Write $R_U$ for the component of $R_v$ with trace zero
precisely in the positions $U\subseteq J$. All irreducibles in that
summand have support $U$, since the only fixed operators in each factor
are scalars.

The projection onto the scalar part at $i$ sends $R_v$ to
$(I_{V_i}/\dim V_i)\otimes\Tr_i R_v$, with $\Tr_i$ the partial trace.
The latter is positive of trace one, so its squared Hilbert--Schmidt norm
is at most one. Since the connected semisimple factors have no nontrivial
characters, $\dim V_i\ge2$. Therefore
\begin{equation}\label{eq:trace}
\sum_{U\subseteq J}\|R_U\|_{\HS}^2=1,\quad
\sum_{U:\,i\notin U}\|R_U\|_{\HS}^2
=\frac{\|\Tr_i R_v\|_{\HS}^2}{\dim V_i}\le\frac12.
\end{equation}
Set $w_i=r_i/n_i$ and $u=\sum_{i\in J} w_i$. For $U\subseteq J$,
$\omega(U)\ge(\omega(J)/u)\sum_{i\in U}w_i$. Summing \eqref{eq:trace}
with these weights gives
$$
\sum_{U\subseteq J}\omega(U)\|R_U\|_{\HS}^2
\ge\frac{\omega(J)}u\sum_{i\in J}w_i
\sum_{U:\,i\in U}\|R_U\|_{\HS}^2
\ge\frac{\omega(J)}2.
$$
This only uses the individual scalar projections and allows arbitrary
entanglement of $v$ across the factors. Applying \eqref{eq:top} to the
conjugation representation yields
$$
\begin{aligned}
|\ip{T_{\widetilde S}(\rho)v}{v}|^2
&\le\frac1{|\widetilde S|}\sum_{g\in\widetilde S}|\ip{\rho(g)v}{v}|^2
=\frac1{|\widetilde S|}\sum_{g\in\widetilde S}
\ip{\rho(g)R_v\rho(g)^*}{R_v}_{\HS}\\
&\le\sum_{U\subseteq J}(1-\alpha_A\omega(U))\|R_U\|_{\HS}^2
\le1-\alpha_A\omega(J)/2.
\end{aligned}
$$
The average is self-adjoint. Taking square roots and using
$\sqrt{1-x}\le1-x/2$ proves \eqref{eq:gap} with $c_A=\alpha_A/4$ both
on $G$ and on its cover.

For a quotient by any closed central subgroup, pull representations back
to $\widetilde G$. Distinct generators remain distinct in the quotient.
Indeed, if their ratio were central, the two underlying matrices in each
factor would differ by a central scalar. Their positive eigenspaces have
dimension $n-s>n/2$ and therefore intersect nontrivially, forcing this
scalar to be one. As we chose only one lift of each element of $S$, the
generators coincide. The pushforward of the uniform measure is thus uniform
on the image set, giving the same estimate on the quotient.

\subsection{The fourth moment obstruction}

\begin{proof}[Proof of Theorem~\ref{thm:upper} and completion of Corollary~\ref{cor:spin}]
In one factor let the group act by conjugation on the real space of
self-adjoint matrices with inner product $\operatorname{Re}\Tr(AB)$.
The real part of the trace is cyclic also for quaternionic matrices,
by $\operatorname{Re}(ab)=\operatorname{Re}(ba)$. Take the tensor square
of this space and complexify it. The coordinate projections $p_j$ are
orthonormal, and $\ip{gp_jg^*}{p_k}=|g_{kj}|^2$. Thus the unit vector
$x=n^{-1/2}\sum_j p_j\otimes p_j$ has coefficient
$$
\ip{gx}{x}=\frac1n\sum_{j,k}|g_{jk}|^4=1-D(g).
$$
Each row contributes at most one to the sum and each unmixed row
contributes one. Hence $0\le D(g)\le r/n$ under the row condition.

Let $x_0$ be the orthogonal projection of $x$ onto the fixed space.
Averaging the coefficient of $x$ and using the sphere moment from
Proposition~\ref{prop:haar} gives $\|x_0\|^2=(b+1)/(nb+1)$.
The unit vector $y=(x-x_0)/\|x-x_0\|$ satisfies
\begin{equation}\label{eq:obstruction}
\ip{gy}{y}=1-\frac{nb+1}{(n-1)b}D(g)\ge1-4r/n.
\end{equation}

For each $i\in J$ take the orthogonal complement of the full fixed space
in this representation. Their tensor product, extended trivially elsewhere,
has only irreducibles of support exactly $J$. When
$\sum_{i\in J}r_i/n_i<1/4$, the coefficients in \eqref{eq:obstruction}
are nonnegative. The tensor of the vectors $y$ has coefficient at least
$1-4\sum_{i\in J}r_i/n_i$ at every element of $S$, by multiplying the
lower bounds. Averaging and decomposing into irreducibles shows that some
constituent has averaging norm at least this large. For larger sums
$\gamma_J(S)\le1$ suffices. Conjugation kills the entire center in each
matrix group. Thus the test pulls back to the covers and descends to
all the stated quotients. Finally, Peter--Weyl gives
$\gamma(S)=\inf_{J\ne\varnothing}\gamma_J(S)$ over finite supports and
$\inf_{J\ne\varnothing}\omega(J)=\inf_i r_i/n_i$.
\end{proof}

If each row has at most two nonzero entries, its fourth power sum is at
least $1/2$, so $D(g)\le r/(2n)$. Since $(nb+1)/(2(n-1)b)\le43/85$
for $n\ge256$ and $b\ge1/2$, the resulting coefficients are positive
for every allowed $r$. With $b_i=\dim_{\R}\K_i/2$, this gives
\begin{equation}\label{eq:refined}
\gamma_J(S)\le1-\prod_{i\in J}
\left(1-\frac{n_i b_i+1}{2(n_i-1)b_i}\frac{r_i}{n_i}\right).
\end{equation}
In choice \textup{(i)} the right side of \eqref{eq:refined} can be divided by
$|S|$, since the coefficient is one on each permutation tuple.

\section{Uniform gaps without a sparsity restriction}\label{sec:transfer}

\subsection{A fixed number of rotations}

The following is the semisimple range of Breuillard and Lubotzky's
Problem~4.1 \cite{BL}, with an absolute bound on the nonconstant spectrum.
One may decrease $\epsilon$ to obtain the strict inequality in that problem.

\begin{corollary}\label{cor:so}
There exist an integer $k$ and $\epsilon>0$ such that for every $n\ge3$
there is a symmetric set of exactly $k$ topological generators of $\SO(n)$
whose unnormalized sum of right translations on $L^2_0(\SO(n))$ has norm
at most $k-\epsilon$.
\end{corollary}

\begin{proof}
For $n\ge256$, take a single factor with $r=n$ in Theorem~\ref{thm:main},
fixing, for instance, $A=1$. For $3\le n<256$ place the local set
$\mathcal L_{\R}$ on every triple. In the unnormalized sum of the
Dirichlet forms, each triple contributes at least
$\delta|\mathcal L_{\R}|D_B$ by Lemma~\ref{lem:local}. Discarding repetitions
costs at most $\binom n3$, so Proposition~\ref{prop:haar} gives a positive
top deficit in this finite range. Removing the identity leaves this
unnormalized deficit unchanged.

For the small dimensions include the three diagonal half-turns in the
first three coordinates, each negating a different pair of axes.
Their product is the identity. Telescoping the difference between this
product and $(-I)^3$ on the representation space gives
$\sum_{j=1}^3\|g_jv+v\|\ge2\|v\|$. Their contribution to the unnormalized
bottom deficit is therefore at least
$\frac12\sum_{j=1}^3\|g_jv+v\|^2\ge2\|v\|^2/3$.
The top gap already implies dense generation.

The cardinalities are bounded. Choose a larger fixed even integer $k$.
For a set of odd size first add a fresh involution, then complete each set
to size $k$ by unused inverse pairs. There are infinitely many involutions
and infinitely many such pairs in $\SO(3)$, hence in each group under
consideration. Each addition increases the norm of the sum by at most
one, preserving the unnormalized absolute deficit.
\end{proof}

\subsection{Transfer from special unitary groups}

We give a second proof to specify how much follows from
\cite[Theorem~2.17 and Corollary~2.18]{ABHHT}. For $n\ge256$ it suffices
to assume bounded sets in $\SU(l)$ with a uniform gap for all nontrivial
irreducible representations, first for all $l\ge2$ and then just for
$l=8^s$, $s\ge1$. The preceding proof and the product construction are
independent of this input.

Take three ordered, disjoint coordinate blocks $B,C,D$ of size $l$.
Identify each pair with $\C^l$ and embed $\SU(l)$ by realification.
In particular, every $R\in\SO(l)$ acts as $\operatorname{diag}(R,R)$
on that pair. Multiplication in the three copies gives
$$
(R,R,I)(R,I,R)(I,R^{-1},R^{-1})=(R^2,I,I).
$$
Each element of $\SO(l)$ has a square root in $\SO(l)$, by pairing
the $-1$ eigenvalues and halving the angles in the real rotation form.
Thus every rotation on $B$ alone is a product of three elements of
these fixed copies.

Partition the coordinates into eight parts of sizes differing by at
most one. For every pair of parts let $B$ be their union and $l=|B|$.
Since $3l\le6\lceil n/8\rceil\le n$, choose the two auxiliary blocks
once for that pair. Take the union $Z$ of the given generating sets
in the three copies for all pairs. If a compact subgroup $K$ has one
of these sets $Y$ with gap $\eta$, and $P_K$ is its Haar projection,
then
$$
2\eta\|(I-P_K)v\|^2\le\frac1{|Y|}\sum_{g\in Y}\|gv-v\|^2,\quad
d_K(v)\le2\|(I-P_K)v\|.
$$
The three-block identity bounds displacement by any rotation on a
pair of parts by a constant times $d_Z(v)$.

For a partition into $a$ parts, at most $\binom a2$ rotations on pairs
of parts suffice to make a matrix block upper triangular by left
multiplication. In a column of blocks, combine the pivot row with one
lower row. The columns in these two rows of the current block column
span a space of dimension at most the size of the pivot row. Rotate
this space into the pivot row, correcting the orientation on its
positive-dimensional orthogonal complement if needed. Both rows
vanish in the earlier block columns. Proceeding through all lower
blocks preserves the zeros already obtained. An orthogonal block
upper triangular matrix is block diagonal, since the inverse is
both upper triangular in blocks and the transpose. Pair off blocks
of negative determinant, treating each pair as one rotation. Each
remaining block of determinant one can be treated together with an
identity block. This adds at most $a$ rotations.

With $a=8$ this gives $d_{\SO(n)}(v)\lesssim d_Z(v)$. On the complement
of the invariant vectors the Haar integral of $\|gv-v\|^2$ is $2\|v\|^2$.
Hence $Z\cup Z^{-1}$ has a uniform top gap, since its size is bounded.
Remove the identity, add the three half-turns and pad as in the proof of
Corollary~\ref{cor:so}.

For the subsequence $8^s$ use $a=64$. Given a union of size $l$, enlarge
it to the least power $m$ of eight at least $l$. We have
$$
3m\le24l\le48\lceil n/64\rceil\le3n/4+48\le n.
$$
Extend the required rotation by the identity on the added coordinates.
The two auxiliary blocks of size $m$ fit, so the same elimination applies.
This transfer gives no bound on mixed rows or separation of repeated factors.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}